\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\dd}{\mathrm d}
\newcommand{\ee}{\mathrm e}
\title{An independent scattering moment in near-extremal\ Reissner--Nordstr\"om radiation\\[3pt]
\large A uniform scaled distributional obstruction to horizon-jet-only transfer}
\author{Lin Tao\\ Independent Researcher, Shanghai, China\\ \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\ \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\date{December 27, 2026 \quad (Revision 1)}
\begin{document}
\maketitle
\begin{abstract}
We ask whether the initial horizon derivative of a massless spherical scalar determines the leading raw radiation at future null infinity of a near-extremal Reissner--Nordstr\"om black hole at retarded time of order the inverse surface gravity. For fixed mass and a fixed positive-width horizon collar, we construct two uniformly regular horizon-penetrating data families with the same prescribed nonzero initial horizon derivative (indeed identical initial horizon jets). Their radiation difference, divided by the square of the surface gravity and expressed in scaled retarded time, converges in distributions on the positive axis to a nonzero inverse-square profile. The coefficient is a separate positive static scattering moment of a compact initial velocity perturbation. We derive the limit from the full radial operator: normalization of the ingoing solution removes its scalar amplitude, a uniform left Wronskian identity fixes its joint scaled slope, and a weighted outgoing Volterra analysis produces the far-region logarithm. A polynomial estimate on the entire scaled Laplace inversion line controls contact terms and large frequencies. The result excludes a common horizon-derivative-only leading law uniformly or at every point of any nondegenerate positive interval, without asserting convergence at a prescribed singleton. An independent fixed-geometry logarithmic argument excludes an exact eventual exponential thermal transfer. The result concerns raw spherical radiation, not an integrated observable or a separately subtracted component.
\end{abstract}

\section{Question, scope and result}
Transient horizon quantities in near-extremal geometries motivate the question of how much initial horizon information is encoded in the outgoing scalar field. Numerical investigations of transient hair include the finite-radius Ori-coefficient extraction of Gonz\'alez-Quesada, Sabharwal and Khanna \cite{GSK}, and the null-infinity observable of Burko, Khanna and Sabharwal \cite{BKS}. The latter includes an integral of the radiation as well as its time-weighted value; it is not the raw radiation trace. Neither numerical finding requires an exact all-profile thermal transfer for the raw field. For fixed subextremal geometry, rigorous work of Angelopoulos, Aretakis and Gajic relates the radiation tail to time-inverted Newman--Penrose constants \cite{AAG18,AAG23}. Those fixed-geometry estimates cannot simply be evaluated at a surface-gravity-dependent time while taking extremality: their constants are not asserted uniform in that limit.

Here we retain the entire asymptotically flat potential, and ask whether there is a common leading law depending only on the prescribed initial horizon derivative. In particular the putative scaled thermal shape is
\[
 K(\xi)=(2\sinh(\xi/2))^{-2},\qquad \xi=\kappa u>0.
\]
The issue is not whether a distinguished component can have a thermal shape; it is whether the full raw radiation at order \(\kappa^2\) is fixed by this one initial datum when other smooth collar data are free.

Fix a mass \(M>0\). For small positive surface gravity \(\kappa\), take the subextremal Reissner--Nordstr\"om (RN) family with that mass and charge magnitude tending to \(M\). Let \(\psi\) be a real, minimally coupled massless scalar satisfying \(\Box_g\psi=0\), with spherical symmetry. Set \(\phi=r\psi\), and denote its radiation by \(\mathcal R_\kappa(u)=\lim_{r\to\infty}\phi(u,r)\). Use the common retarded clock fixed in Section~\ref{sec:data}; no profile-dependent translation is permitted. The initial data are smooth on a spacelike slice crossing the future horizon and supported, in the exterior, within a fixed positive radial distance of the horizon. Uniform regularity means bounded fixed finite-order data norms in regular coordinates on this collar; for each fixed order the constructed families have a uniform bound. A stipulated bound is assumed to admit a baseline with the specified nonzero horizon derivative and slack for a small smooth bump. No growing norm or growing collar is used.

\begin{theorem}[Same-horizon-jet obstruction]\label{thm:main}
For every fixed positive collar width and prescribed nonzero \(H_0=\partial_r|_v\phi\) at initialization on the horizon, there exist two such uniformly regular data families on the same slice family, with exactly equal \(H_0\) and identical initial horizon jets. Writing \(D_\kappa=\mathcal R_\kappa^B-\mathcal R_\kappa^A\), there is a fixed smooth nonnegative nonzero velocity bump \(g\) in a compact tortoise interval strictly inside the collar and separated from the horizon, such that
\begin{equation}
\lim_{\kappa\downarrow0}\int_\R\chi(\xi)\kappa^{-2}D_\kappa(\xi/\kappa)\,\dd\xi
=-2MF_*\int_0^\infty\frac{\chi(\xi)}{\xi^2}\,\dd\xi,
\quad \chi\in C_c^\infty((0,\infty)),
\label{eq:main}
\end{equation}
where \(F_*=\int_\R r_{\rm ext}(x)g(x)\,\dd x>0\) and \(r_{\rm ext}\) is the inverse extremal radius map with the common anchor. The bump can be rescaled to fit any positive slack about the baseline.
\end{theorem}

\begin{corollary}\label{cor:interval}
A universal common \(H_0\)-only order-\(\kappa^2\) radiation limit fails uniformly, and also fails as an all-points convergence assertion, on every interval \([\alpha,\beta]\) with \(0<\alpha<\beta\). Even along any sequence \(\kappa_j\downarrow0\), the difference cannot converge to zero at every point of that interval after scaling. An exact full eventual thermal law is also false within this data class.
\end{corollary}

The novelty of the theorem is the uniform near-extremal scaled distributional obstruction, rather than the existence of the familiar fixed-geometry Price tail. We exhibit a second functional that survives at the same scale as the proposed horizon signal. We neither derive a full expansion of arbitrary nonzero-\(H_0\) data nor prove pointwise asymptotics of this difference at a specified positive time. The scope is linear spherical test fields on fixed RN backgrounds.

\section{Geometry, retarded origin and admissible data}\label{sec:data}
Write
\[
 r_\pm=M\pm\sqrt{M^2-Q^2},\qquad d=r_+-r_-=2\kappa r_+^2,
 \qquad f(r)=\frac{(r-r_+)(r-r_-)}{r^2}.
\]
Choose a fixed \(r_0>M\) strictly in the collar for all small \(\kappa\), and define the tortoise coordinate \(x=x_\kappa(r)\) by \(\dd x/\dd r=f^{-1}\), \(x_\kappa(r_0)=0\). Its inverse is \(r=r_\kappa(x)\). With \(u=t-x\), \(v=t+x\), the regular ingoing metric is \(-f\dd v^2+2\dd v\dd r+r^2\dd\Omega^2\). The origin is thus calibrated to the auxiliary initialization at \(r_0\). The anchored tortoise map has finite smooth limits on radial compacts above \(M\), and the inverse maps converge smoothly on finite \(x\)-intervals by the ODE \(r_x=f\). All logarithms of dimensional variables below are understood in fixed mass units. A change of fixed reference units in the logarithm produces only an analytic linear term in frequency.

In spherical symmetry the wave equation for \(\phi\) is exactly
\begin{align}
 2\phi_{vr}+\partial_r(f\phi_r)-\frac{f'}r\phi&=0,\notag\\
 (\partial_t^2+L_\kappa)\phi=0,\qquad L_\kappa&=-\partial_x^2+V_\kappa(x),\qquad V_\kappa=f f'/r.
 \label{eq:pde}
\end{align}
Here \(f'\) is the radial derivative of \(f\); elsewhere primes on functions of \(x\) denote \(x\)-derivatives. The change to \((t,x)\) uses \(\partial_r|_v=f^{-1}(\partial_x-\partial_t)\) and \(\partial_v|_r=\partial_t\). Outside the horizon \(V_\kappa\ge0\), since \(f'=2(Mr-Q^2)/r^3\ge0\). At the horizon \(f=0\), \(f'=2\kappa\) and the exact transport equation for \(H(v)=\partial_r|_v\phi(v,r_+)\) is
\[
 H_v+\kappa H=\kappa\phi(v,r_+)/r_+ .
\]
The extremal transverse jet is conserved; at positive \(\kappa\) the equation is forced. We prescribe \(H_0\) in the normalization just given; a convention with the coefficient \(r_+H_0\) is equivalent after the corresponding rescaling of the prescribed trace.

Choose finite \(a<b\) near \(x=0\) and \(g\in C_c^\infty((a,b))\), \(g\ge0\), \(g\not\equiv0\). By compact convergence of the inverse map the radial images stay a fixed positive distance both from the horizon and from the outer collar edge for sufficiently small \(\kappa\). Consider the auxiliary exterior solution on the entire tortoise line with
\begin{equation}
 \phi(0,x)=0,\qquad \partial_t\phi(0,x)=g(x).
 \label{eq:aux}
\end{equation}
The slice \(t=0\) alone does not cross the future horizon. To embed these data physically, choose fixed radii \(M<r_2<r_1\) below the support, with \(x_\kappa(r_1)<a\). Set a slice \(v=h_\kappa(r)=x_\kappa(r)\) on \(r\ge r_1\). Below that radius interpolate smoothly between \(h_\kappa'=1/f\) and a fixed small positive constant, with the interpolation contained above \(r_2\), so that \(0<h_\kappa'\le1/f\) throughout the exterior. Integrate inward from \(r_1\) and extend across the horizon with the constant slope. The induced radial metric is \(2h_\kappa'-f(h_\kappa')^2>0\), uniformly nondegenerate in the near-horizon regular region. Since \((h_\kappa-x_\kappa)'\le0\) below \(r_1\), we have \(t=h_\kappa-x_\kappa\ge0\), and \(v=h_\kappa\le x_\kappa(r_1)<a\). Finite speed for (\ref{eq:pde}) gives support \(a-t\le x\le b+t\) for the auxiliary solution at \(t\ge0\); it is zero in an open neighborhood of the inner portion of this physical slice. Its restriction and normal derivative therefore extend as zero through the horizon. On the outer portion they are exactly the data (\ref{eq:aux}), with the normal derivative a uniformly smooth multiple of \(g\) (or \(g/r\) for \(\psi\)). Domain of dependence and uniqueness identify the future exterior radiation with that of the auxiliary solution. The zero difference may be extended further inside without altering this future exterior.

For the baseline choose a trace \(\phi=H_0(r-r_+)\) near the initial horizon section, cut off smoothly within the collar, and prescribe \(T\phi=0\) near that section, where \(T=\partial_v=\partial_t\); extend the velocity smoothly with the same support bound. The slice tangent \(S=\partial_r|_v+h_\kappa'T\) and \(T\) are independent in the regular radial plane, including at the horizon where \(T\) is null, not timelike. A future normal is
\[
 n=\frac{h_\kappa'\partial_v+(fh_\kappa'-1)\partial_r}
 {\sqrt{2h_\kappa'-f(h_\kappa')^2}} .
\]
The trace derivative and \(T\phi\) specify regular normal data and give exactly \(\partial_r|_v\phi=H_0\) at the section. Smooth cutoff in radial distance, and extension into the interior, give uniform bounds. The second family is the baseline plus the difference (\ref{eq:aux}) restricted to the physical slice. Since this difference vanishes in an open horizon neighborhood, all initial jets coincide exactly. A fixed positive rescaling of \(g\) fits any allowed slack. This proves the physical admissibility of the construction; the proof henceforth concerns only the difference, not the unknown baseline.

\section{Exact radiation transform and zero-energy basis}
For \(\Rea s>0\) define left and right Jost solutions by
\[
 j_-''=(V_\kappa+s^2)j_-,\quad j_-\sim \ee^{sx}\ (x\to-\infty),
 \qquad
 j_+''=(V_\kappa+s^2)j_+,\quad j_+\sim\ee^{-sx}\ (x\to+\infty).
\]
Their construction is given below. Define \(W_j=j_-'j_+-j_-j_+'\), independent of \(x\). It is nonzero for \(\Rea s>0\), since otherwise there would be a decaying nonzero solution at both ends with eigenvalue \(-s^2\) for the nonnegative self-adjoint operator \(L_\kappa\) on the line. The kernel of \((L_\kappa+s^2)^{-1}\) is \(j_-(s,\min(x,y))j_+(s,\max(x,y))/W_j\): its derivative jump is \(-1\), the sign required for \(-\partial_x^2\). The time transform of (\ref{eq:aux}) has right-hand side \(g\) under \(L_\kappa+s^2\). Therefore the radiation transform is
\begin{equation}
 F_\kappa(s)=\int_\R\ee^{-su}D_\kappa(u)\,\dd u
 =\frac{\int_\R j_-(s,y)g(y)\,\dd y}{W_j(s)} .
 \label{eq:transform}
\end{equation}
To justify the radiation trace and the limit in this identity, positive conserved energy gives \(\|\phi_x(t)\|_2\le\|g\|_2\). Vanishing at the forward support edge \(b+t\) yields, for \(x\ge b\),
\[
 |\phi(t,x)|\le\|g\|_2\sqrt{(b+t-x)_+},\qquad t\ge0.
\]
It vanishes for \(t<x-b\). In null coordinates \(\phi_{uv}=-V_\kappa((v-u)/2)\phi/4\); integrate from \(u_0<-b\), where the field vanishes, to fixed \(u\). The right potential estimate (\ref{eq:rightpot}) below then gives \(|\phi_v|\le C(1+v)^{-3}\) on compact \(u\)-intervals for large \(v\). Thus the radiation exists continuously, uniformly as a limit on each compact interval, with support bounded below by \(-b\) and bound \(\|g\|_2\sqrt{(b+u)_+}\). Changing variable \(u=t-x\) in the time transform and multiplying by \(\ee^{sx}\) permits dominated convergence as \(x\to\infty\), proving (\ref{eq:transform}). In particular the following estimate holds on the \emph{entire} line \(\Rea s=\kappa\):
\begin{equation}
 |F_\kappa(s)|\le \|g\|_2\ee^{\kappa b}\Gamma(3/2)\kappa^{-3/2}.
 \label{eq:high}
\end{equation}
No oscillatory decay of the resolvent is assumed in this safeguard.

The zero-energy basis is explicitly
\[
 a_\kappa(x)=r_\kappa(x),\qquad
 b_\kappa(x)=r_\kappa(x)\int_{r_\kappa(x)}^\infty
 \frac{\dd\rho}{(\rho-r_+)(\rho-r_-)}
 =\frac{r}{d}\log\frac{r-r_-}{r-r_+}.
\]
At extremality \(b_*=r/(r-M)\). Both satisfy \(L_\kappa a_\kappa=L_\kappa b_\kappa=0\), as \(a''=ff'=Va\), and the radial integral \(I=b/r\) has \(I_x=-1/r^2\) so that cross terms in \((rI)''\) cancel. We suppress the subscript \(\kappa\) on \(a,b,V\) where unambiguous (the symbol \(b\) as a support endpoint is used only in the support and energy bounds). The normalization is
\begin{equation}
 a'b-ab'=1.\label{eq:static}
\end{equation}
The left limit of \(a\) is \(r_+\) and the right limit of \(b\) is 1, with corresponding derivatives tending to zero. The static Jost solutions are \(a/r_+\) and \(b\), by uniqueness of the half-line normalization. Thus the zero-frequency limit of (\ref{eq:transform}) is
\[
 F_{\kappa0}=\int a_\kappa(y)g(y)\,\dd y>0,\qquad
 F_{\kappa0}\longrightarrow F_*=\int r_{\rm ext}(y)g(y)\,\dd y>0.
\]
Here the zero-frequency value is a transform limit, not an assumption of absolute time integrability.

\section{Uniform potential and Volterra estimates}
All constants henceforth are independent of small positive \(\kappa\) unless explicitly indexed; dependence on the fixed mass, collar, anchor and bump is allowed. For \(x\ge0\), asymptotic expansion of the exact RN coefficients gives
\begin{equation}
 0\le V_\kappa(x)\le C(1+x)^{-3},\qquad
 V_\kappa(x)=2M x^{-3}+O(x^{-4}\log(2+x))\quad(x\to\infty).
 \label{eq:rightpot}
\end{equation}
Indeed \(f=1-2M/r+Q^2/r^2\) yields \(V=2M/r^3+O(r^{-4})\) and the anchored integral satisfies \(x=r+2M\log r+O(1)\), uniformly. Compact radii above the anchor pose no singularity. The coefficient \(2M\) is independent of charge.

On the left set \(X=-x\), \(h=r-r_+\). For \(r\le r_0\) we have \(h_x=f\ge c h(h+d)\) and \(V\le Ch(h+d)^2\) from the explicit radial derivatives. Integrating \(\partial_x\log[h/(h+d)]\ge cd\) backward gives
\[
 h(-X)\le \frac{d}{\ee^{cdX}(1+d/h(0))-1}\le \frac{C}{1+X}.
\]
The second bound follows from \(\ee^{cdX}-1\ge cdX\) and bounded \(h(0)\) for small \(X\). When \(dX\le1\) we also have \(h+d\le C/(1+X)\); when \(dX\ge1\), \(h\le Cd\ee^{-cdX}\), \(h+d\le Cd\), and \(d^3\ee^{-cdX}\le C X^{-3}\). Consequently
\begin{equation}
 0\le V_\kappa(-X)\le C(1+X)^{-3},\qquad
 r_\kappa(-X)-r_+\le C/(1+X).
 \label{eq:leftpot}
\end{equation}
This covers the long throat and the eventual exponential end without a uniform exponential rate.

On either outward half-line \(X\ge0\), put \(U_\kappa(X)=V_\kappa(\pm X)\). For the decaying Jost solution write \(j=\ee^{-sX}H(s,X)\). The equation \(H''-2sH'=UH\), \(H(\infty)=1\), gives the integral equations
\begin{align}
 H=1+T_s H,\qquad (T_s q)(X)&=\int_X^\infty K_s(Y-X)U_\kappa(Y)q(Y)\,\dd Y,\notag\\
 K_s(t)=\int_0^t\ee^{-2s q}\,\dd q,\quad K_0(t)&=t,
\qquad H'(X)=-\int_X^\infty\ee^{-2s(Y-X)}U_\kappa(Y)H(s,Y)\,\dd Y.
 \label{eq:volterra}
\end{align}
For \(\Rea s\ge0\), \(|K_s(t)|\le t\) and \(|K_s(t)-t|\le\min(|s|t^2,2t)\). Ordered integration bounds the \(n\)-th iterate on bounded functions by \(S_\kappa(X)^n/n!\), with \(S_\kappa(X)=\int_X^\infty(1+Y)U_\kappa(Y)\dd Y\le C/(1+X)\). This constructs the unique bounded solution with \(H=1+O((1+X)^{-1})\) uniformly, supplies its derivative, and identifies the static normalization stated above. Subtracting the equations at \(s\) and zero gives \((I-T_s)(H(s)-H(0))=(T_s-T_0)H(0)\). Split the source integral at \(t=1/|s|\); the small-\(t\) bound involves \(|s|\int t^2(1+t)^{-3}\dd t\), the tail \(\int t(1+t)^{-3}\dd t=O(|s|)\). The uniform inverse proves
\begin{equation}
 \|H(s)-H(0)\|_\infty\le C|s|(1+|\log|s||)
 \quad(0<|s|\le s_0,\ \Rea s\ge0).
 \label{eq:continuity}
\end{equation}
The differentiated equation gives the same bound for the derivative difference, since \(|\ee^{-2st}-1|\le2|s|t\) and the first potential moment is finite. At the anchor the Jost values and derivatives have that continuity as well. Dominated ordered integrals and compact convergence of the potentials give the corresponding static limits as \(\kappa\to0\).

\section{Normalized left solution and joint scaled slope}
Let \(A_\kappa(s,x)=r_0 j_-(s,x)/j_-(s,0)\). The normalization is legal for fixed sufficiently small \(s_0\), since (\ref{eq:continuity}) gives \(j_-(s,0)=r_0/r_++O(|s|(1+|\log|s||))\), uniformly away from zero. We have \(A_\kappa(0)=a_\kappa\) and \(A_\kappa(s,0)=r_0\). This rescales the numerator and denominator in (\ref{eq:transform}) identically. The exact static-to-frequency Wronskian identity follows by integrating \((a j_-'-a'j_-)'=s^2 a j_-\), with zero left boundary term for \(\Rea s>0\):
\begin{equation}
 a(0)j_-'(s,0)-a'(0)j_-(s,0)=s^2\int_{-\infty}^0 a(x)j_-(s,x)\,\dd x .
 \label{eq:leftwr}
\end{equation}
On \(\Rea s=\kappa\), write \(j_-(s,x)=\ee^{sx}H_-(s,-x)\). By (\ref{eq:leftpot}) and (\ref{eq:volterra}), \(a(-X)H_-(s,X)=r_++O((1+X)^{-1})\), uniformly. Therefore
\[
 \int_{-\infty}^0 a j_-\,\dd x
 =\frac{r_+}{s}+O(1+|\log\kappa|),
\]
where the error is bounded by \(C\int_0^\infty\ee^{-\kappa X}(1+X)^{-1}\dd X\). This estimate holds for every imaginary part; in particular the main integral is \(r_+/s\), not \(r_+/\kappa\). Multiplying (\ref{eq:leftwr}) by \(r_0/j_-(s,0)\) yields the full bound
\begin{equation}
 \left.(a A_\kappa'-a'A_\kappa)\right|_{0}
 =r_+^2s+O\!\left(|s|^2[1+|\log\kappa|+|\log|s||]\right),
 \quad \Rea s=\kappa,\ |s|\le s_0.
 \label{eq:leftslope}
\end{equation}
Since \(a(0)=A_\kappa(s,0)=r_0\), this fixes the perturbation of the initial derivative. On any fixed compact \(J\) containing the anchor and the support, finite-interval ODE propagation of
\[
 (A_\kappa-a_\kappa)''=V_\kappa(A_\kappa-a_\kappa)+s^2 A_\kappa
\]
is uniformly bounded (the coefficient matrix is uniformly bounded there). At \(s=\kappa z\) for each fixed \(\Rea z=1\), the remainder in (\ref{eq:leftslope}) divided by \(|s|\) tends to zero. Variation of constants and compact convergence give
\begin{equation}
 A_\kappa(s,\cdot)=a_\kappa+s A_{1,*}+o(|s|)
 \quad\text{in }C^1(J),\qquad
 A_{1,*}''=V_*A_{1,*},\quad A_{1,*}(0)=0,\quad A_{1,*}'(0)=M^2/r_0 .
 \label{eq:alead}
\end{equation}
The slope is independent of \(z\). The quantitative compact bound, on the entire low-frequency portion of the line, is
\begin{equation}
 \|A_\kappa(s)-a_\kappa\|_{C^1(J)}
 \le C_J\bigl[|s|+|s|^2(1+|\log\kappa|+|\log|s||)\bigr].
 \label{eq:abound}
\end{equation}
Indeed the forcing contributes at most \(C_J|s|^2\) because \(A_\kappa\) is bounded on \(J\), and (\ref{eq:leftslope}) controls the initial derivative. Independently (\ref{eq:continuity}) at the anchor for value and derivative, with the same propagation, gives
\[
 \|A_\kappa(s)-a_\kappa\|_{C^1(J)}\le C_J|s|(1+|\log|s||)
 \quad(\Rea s>0,\ |s|\le s_0).
\]
The latter small bound is needed for denominator control when the coarse logarithm of \(\kappa\) in (\ref{eq:abound}) is large. The ingoing normalized solution, not its separate amplitude, is what enters the radiation quotient. No order-\(s\) nonanalytic term remains in this compact-source left matching; this argument does not treat source integrals extending to the horizon.

\section{Outgoing logarithm and weighted Volterra inverse}
Work on the right half-line with \(H(0,X)=b_\kappa(X)\) and \(d_s=(T_s-T_0)b_\kappa\). For fixed \(X\) and \(t=Y-X\), split
\[
 U_\kappa(X+t)b_\kappa(X+t)=\frac{2M}{(1+t)^3}+E_\kappa(X,t).
\]
From (\ref{eq:rightpot}) and \(b_\kappa=1+O((1+X)^{-1})\),
\begin{equation}
 \int_0^\infty t^2|E_\kappa(X,t)|\,\dd t\le C[1+\log(2+X)].
 \label{eq:remainder}
\end{equation}
For \(t\le2(1+X)\), bound both terms by \(C(1+t)^{-3}\). For \(t>2(1+X)\), the shift of the inverse cube and the asymptotic remainder give \(C[(1+X)+\log(2+t)]/(1+t)^4\). The first weighted integral grows at most logarithmically, the second is uniformly bounded. At each fixed \(X\) the same majorants are integrable uniformly in \(\kappa\). Since \((K_s-t)/s\to-t^2\) and its modulus is at most \(t^2\), the contribution of \(E_\kappa\) to \(d_s/s\) converges jointly to \(-\int t^2 E_*(X,t)\dd t\).

For the reference term put \(P_s(t)=K_s(t)-t\). Then \(P_s'=\ee^{-2st}-1\) and \(P_s''=-2s\ee^{-2st}\). Twice integrating by parts (\(P_s(0)=P_s'(0)=0\), \(P_s=O(t)\), \(P_s'=O(1)\)) gives
\begin{align}
 \frac1s\int_0^\infty\frac{K_s(t)-t}{(1+t)^3}\,\dd t
 &=\frac1{2s}\int_0^\infty\frac{P_s''(t)}{1+t}\,\dd t\notag\\
 &=-\int_0^\infty\frac{\ee^{-2st}}{1+t}\,\dd t=-\ee^{2s}E_1(2s)\notag\\
 &=\log s+\log 2+\gamma+O(|s|(1+|\log|s||)).
 \label{eq:log}
\end{align}
Here \(E_1(w)=\int_1^\infty\ee^{-wq}\dd q/q\), \(\gamma\) is Euler's constant, and \(\log\) is the principal logarithm on the right half-plane. The expansion follows from \(E_1'(w)=-\ee^{-w}/w\) and \(E_1(w)=-\gamma-\log w-\sum_{n\ge1}(-w)^n/(n\, n!)\); the remainder is uniform near zero in the right half-plane. Thus as \(\kappa\to0\), \(s\to0\), \(\Rea s>0\),
\begin{align}
 d_s(X)/s-2M\log s&\longrightarrow d_{1,*}(X)
 =2M(\log2+\gamma)-\int_0^\infty t^2 E_*(X,t)\,\dd t,\notag\\
 |d_s(X)/s-2M\log s|&\le Cw(X),\qquad w(X)=1+\log(2+X).
 \label{eq:ds}
\end{align}
The logarithmic coefficient comes from the actual large-radius potential, not a near-horizon boundary approximation.

The logarithm multiplies the full outgoing static mode after Volterra propagation. Indeed set
\[
 Q_s(X)=\frac{H(s,X)-b_\kappa(X)-2Ms\log s\, b_\kappa(X)}s.
\]
Using \((I-T_s)b_\kappa=1-d_s\), the exact equation is
\begin{equation}
 (I-T_s)Q_s=d_s/s-2M\log s+2M\log s\,d_s .
 \label{eq:Qs}
\end{equation}
The last term is uniformly \(O(|s|(1+|\log|s||)^2)\) by the source estimate used in (\ref{eq:continuity}). For the weighted norm \(\|q\|_w=\sup_X|q(X)|/w(X)\) and \(\|q\|_w\le1\), ordered integration gives
\[
 \frac{|T_s^n q(X)|}{w(X)}\le
 \frac{1}{n!}\left(\int_X^\infty (1+Y)U_\kappa(Y)w(Y)\,\dd Y\right)^n.
\]
For \(n\ge1\) the last variable's weight is bounded by the product of all weights, since \(w\ge1\); the integral majorant is uniformly finite by \(U_\kappa(Y)(1+Y)w(Y)\le Cw(Y)/(1+Y)^2\). The bounded weighted inverse therefore gives \(|Q_s(X)|\le Cw(X)\). Dominated convergence for each ordered integral followed by the uniform factorial bound shows that at fixed \(X\),
\[
 Q_s(X)\to Q_{1,*}(X)=(I-T_{0,*})^{-1}d_{1,*}(X).
\]
Differentiating (\ref{eq:volterra}) and subtracting the zero-frequency derivative equation gives exactly
\begin{align*}
 Q_s'(X)={}&-\int_X^\infty\ee^{-2s(Y-X)}U_\kappa(Y)Q_s(Y)\,\dd Y\\
 &-(1+2Ms\log s)\int_X^\infty
 \frac{\ee^{-2s(Y-X)}-1}{s}U_\kappa(Y)b_\kappa(Y)\,\dd Y .
\end{align*}
The integrands are dominated by \(CU_\kappa(Y)w(Y)\) and \(C(Y-X)(1+Y)^{-3}\), respectively, with integrable uniform majorants. At zero the derivative has a bounded joint limit \(Q_{1,*}'(0)\), obtained by differentiating the limiting Volterra equation (or by integrating the derivative limits on compacts). Since \(j_+=\ee^{-sx}H\), this proves the full vector expansion at the anchor:
\begin{equation}
 \begin{pmatrix}j_+\\ j_+'\end{pmatrix}
 = (1+2Ms\log s)\begin{pmatrix}b_\kappa\\ b_\kappa'\end{pmatrix}
 +s\begin{pmatrix}B_{1,*}\\ B_{1,*}'\end{pmatrix}+o(|s|),
 \quad
 \begin{cases}
 B_{1,*}=Q_{1,*}(0),\\
 B_{1,*}'=Q_{1,*}'(0)-b_*(0).
 \end{cases}
 \label{eq:bexpand}
\end{equation}
In particular the remainder after subtracting just the static and logarithmic vectors is bounded by \(C|s|\), uniformly for small \(|s|\) in \(\Rea s>0\). The derivative contribution \(-sH\) is essential for the finite slope, though it does not change the logarithmic coefficient. Both components of that coefficient are fixed by the weighted inverse, and the linear vector is real and independent of the path of \(s\) to zero.

\section{Scaled quotient and full vertical-line bound}
Use the normalized quotient \(F_\kappa(s)=N_\kappa(s)/W_\kappa(s)\), where
\[
 N_\kappa(s)=\int A_\kappa(s,y)g(y)\,\dd y,\qquad
 W_\kappa(s)=\left.(A_\kappa'j_+-A_\kappa j_+')\right|_0 .
\]
At zero, \(W_\kappa(0)=1\) exactly by (\ref{eq:static}). For \(s=\kappa z\) at each fixed \(\Rea z=1\), (\ref{eq:alead}) and (\ref{eq:bexpand}) give
\begin{align*}
 N_\kappa(s)&=F_{\kappa0}+s n_{1,*}+o(|s|),\
 W_\kappa(s)&=1+2Ms\log s+s w_{1,*}+o(|s|),\
 n_{1,*}&=\int A_{1,*}g\,\dd y,\\
 w_{1,*}&=(A_{1,*}'b_*-A_{1,*}b_*')(0)\\
 &\quad +(a_*'B_{1,*}-a_*B_{1,*}')(0).
\end{align*}
Cross terms are \(O(s^2\log s)=o(|s|)\). When \(s_0\) is chosen small enough the uniform small bound from (\ref{eq:continuity}) and compact ODE propagation ensures \(|W_\kappa-1|\le C|s|(1+|\log|s||)\le1/2\). Expanding the reciprocal and using \(F_{\kappa0}\to F_*\) yields
\begin{equation}
 \begin{split}
 F_\kappa(\kappa z)&=F_{\kappa0}-2MF_{\kappa0}\kappa z\log(\kappa z)
                      +\kappa z C_*+o(\kappa),\\
 C_*&=n_{1,*}-F_*w_{1,*}.
 \end{split}
 \label{eq:quotient}
\end{equation}
The constant is real and independent of \(z\); keeping \(F_{\kappa0}\) inside the large logarithm avoids requiring any rate of convergence of the static moment. The negative sign of the logarithm in the quotient comes from the inverse Wronskian.

This fixed-\(z\) expansion alone would not justify inversion. On the whole portion \(\Rea s=\kappa,\ |s|\le s_0\) write \(L=1+|\log|s||\) and \(L_\kappa=1+|\log\kappa|\). By (\ref{eq:abound}), (\ref{eq:bexpand}) and bounded static vectors,
\begin{align*}
 |N_\kappa-F_{\kappa0}|&\le C[|s|+|s|^2(L_\kappa+L)],\\
 |W_\kappa-1-2Ms\log s|&\le C[|s|+|s|^2(L_\kappa+L^2)] .
\end{align*}
For the second bound the product of perturbation vectors is controlled by the general small \(O(|s|L)\) bound for each vector, not by multiplying two coarse \(L_\kappa\) estimates. Using \(W^{-1}=1-(W-1)+(W-1)^2/W\) and \(|W|\ge1/2\), the reciprocal remainder multiplied by the bounded \(F_{\kappa0}\) is \(O(|s|^2L^2)\). The numerator perturbation divided by \(W\) is at most twice its bound. Thus the uniform quantitative estimate is
\begin{equation}
 \left|F_\kappa(s)-F_{\kappa0}+2MF_{\kappa0}s\log s\right|
 \le C\left[|s|+|s|^2(1+|\log\kappa|+|\log|s||^2)\right].
 \label{eq:lowbound}
\end{equation}
No restriction to small imaginary \(z\) is imposed within this low-frequency region.

Set \(z=1+i\eta\) and define the contact-subtracted transform
\[
 G_\kappa(z)=\kappa^{-1}(F_\kappa(\kappa z)-F_{\kappa0})+2MF_{\kappa0}z\log\kappa.
\]
Equation (\ref{eq:quotient}) gives, pointwise on the line,
\[
 G_\kappa(z)\longrightarrow -2MF_*z\log z+C_*z .
\]
In the low-frequency region choose \(s_0<1\), so \(\kappa\le|s|\le s_0\), \(|\log|s||\le|\log\kappa|\). Dividing (\ref{eq:lowbound}) by \(\kappa\) and combining logarithms gives the bound
\[
 |G_\kappa(z)|\le C\bigl(|z\log z|+|z|+
                 \kappa|z|^2(1+|\log\kappa|+|\log\kappa|^2)\bigr).
\]
The factor multiplying \(|z|^2\) is uniformly bounded. On the complement \(|\kappa z|>s_0\), the high-frequency bound (\ref{eq:high}) gives
\[
 \kappa^{-1}|F_\kappa(\kappa z)|\le C\kappa^{-5/2}
 \le C s_0^{-5/2}|z|^{5/2}.
\]
Also \(1/\kappa\le |z|/s_0\) and \(|\log\kappa|\le\log(|z|/s_0)\) for small \(\kappa<1\). This dominates both subtraction terms by a fixed polynomial. Together the two estimates give the key global majorant
\begin{equation*}
 \sup_{0<\kappa\le\kappa_0}|G_\kappa(1+i\eta)|\le C(1+|\eta|)^3,
 \qquad \eta\in\R .
\end{equation*}
There is no uncovered transition strip or high-frequency assumption about the continuation of the radial resolvent.

\section{Distributional inversion and consequences}
The bilateral Laplace transform of \(d_\kappa(\xi)=\kappa^{-2}D_\kappa(\xi/\kappa)\) is \(\kappa^{-1}F_\kappa(\kappa z)\), by \(\xi=\kappa u\). It is supported below by \(-\kappa b\) and exponentially weighted integrable on \(\Rea z=1\) by the energy estimate. The transforms of \(\delta_0\) and \(\delta_0'\) are \(1\) and \(z\); accordingly \(G_\kappa\) corresponds to
\[
 d_\kappa-(F_{\kappa0}/\kappa)\delta_0+2MF_{\kappa0}\log\kappa\,\delta_0'.
\]
Every test \(\chi\in C_c^\infty((0,\infty))\) kills both contacts for every \(\kappa\). Fourier inversion on the weighted line (equivalently inversion of \(\ee^\xi\chi(\xi)\) followed by Fubini for the weighted integrable radiation) then gives
\[
 \int\chi(\xi)d_\kappa(\xi)\,\dd\xi
 =\frac1{2\pi}\int_\R G_\kappa(1+i\eta)
       \left[\int_\R\chi(\xi)\ee^{(1+i\eta)\xi}\,\dd\xi\right]\dd\eta.
\]
The bracket is rapidly decreasing; the uniform cubic majorant gives an integrable dominator. Dominated convergence replaces \(G_\kappa\) by its fixed-\(z\) limit. No absolute Bromwich integrability of \(F_\kappa\) itself is needed.

For the inverse and its sign, define the causal distribution \(P\) by the convergent action
\[
 \langle P,\theta\rangle=\int_0^\infty
 \frac{\ee^{-t}\theta(0)-\theta(t)}t\,\dd t .
\]
Its Laplace transform on \(\Rea z>0\) equals \(\log z\), by differentiating the integral of \((\ee^{-t}-\ee^{-zt})/t\) with respect to \(z\) and taking its value zero at \(z=1\). On \(t>0\) its restriction is \(-1/t\), so \(P'\) has transform \(z\log z\) and restricts there to \(+1/t^2\). The term \(C_*z\) is another contact derivative, irrelevant on positive times. Hence the inversion is precisely (\ref{eq:main}); this completes the proof of Theorem~\ref{thm:main}. In particular shifts of the common clock bounded in mass units, or with \(\kappa\) times the shift tending to zero, preserve the conclusion: the corresponding translated tests tend smoothly to the original test, remain supported away from zero, and have uniformly rapidly decreasing weighted Fourier transforms, to which the same bound applies.

\subsection{Uniform and all-points failure}
Take \(I=[\alpha,\beta]\), \(0<\alpha<\beta\). For any nonnegative nonzero test compactly supported in its interior, (\ref{eq:main}) gives
\[
 \liminf_{\kappa\downarrow0}\sup_{\xi\in I}|d_\kappa(\xi)|
 \ge 2MF_*\frac{\int\chi(\xi)\xi^{-2}\dd\xi}{\int\chi(\xi)\dd\xi}>0 .
\]
Thus a common uniform \(H_0\)-only law is impossible. For the all-points assertion fix any sequence \(\kappa_j\downarrow0\) and suppose \(d_j=d_{\kappa_j}\to0\) at every point of \(I\). Each \(d_j\) is continuous. Pointwise boundedness implies that the relatively closed sets
\[
 E_m=\{\xi\in I: |d_j(\xi)|\le m\ \text{for every }j\},\quad m\in\mathbb N,
\]
cover the complete interval. Baire's theorem gives an \(E_m\) with nonempty relative interior, hence containing an open subinterval of positive length. Choose a nonnegative nonzero smooth test compactly supported there. On its support the sequence is uniformly bounded, so pointwise convergence and dominated convergence would force the pairing to zero. This contradicts (\ref{eq:main}). Consequently the two same-jet profiles cannot both satisfy the same leading law at every point of any such interval, even along a subsequence. This does not establish a discrepancy at each point or a preassigned singleton.

The power shape \(\xi^{-2}\) and the thermal shape \(K(\xi)\) are not proportional on any positive interval: their ratio \((2\sinh(\xi/2)/\xi)^2\) is strictly increasing (\(y\cosh y-\sinh y>0\) for \(y>0\)). Even an exact full thermal ansatz with profile-dependent scalar amplitude on the scaled window fails: if \(d_\kappa=c_\kappa K\) there, one nonnegative test fixes the limit of \(c_\kappa\); another supported where the ratio takes different values fixes a different limit. The same logic excludes a leading thermal approximation with vanishing distributional error. The independent positive moment \(F_*\) can be varied by rescaling the bump without altering the horizon jets. This does not exclude an isolated thermal component with additional data constraints or a suitable subtraction.

\subsection{Separate fixed-geometry contradiction}
At each fixed \(\kappa>0\), the actual left potential has an exponential tail, so the left Jost Volterra series is analytic near \(s=0\) in a \(\kappa\)-dependent disk. Specifically \(|K_s(t)|\le t\ee^{2|\Rea s|t}\) and the left exponential moment controls the ordered integrals there; the static nonzero normalization permits analytic division. With \(\kappa\) now fixed the same right calculation (\ref{eq:remainder})--(\ref{eq:bexpand}) gives the same logarithmic coefficient and a bounded order-\(s\) remainder. The ensuing exact quotient obeys
\[
 F_\kappa(s)=F_{\kappa0}-2MF_{\kappa0}s\log s+O_\kappa(|s|)
 \qquad (s\to0,\ \Rea s>0).
\]
Its real-axis difference quotient is logarithmically divergent, since \(F_{\kappa0}>0\). A trace equal to a pure thermal exponential-decaying kernel at all sufficiently late \(u\) would have a Laplace transform analytic through zero: the earlier portion is continuous and supported below by finite \(-b\), and the eventual thermal tail decays exponentially at fixed \(\kappa\). The same applies to a difference of two such traces with different coefficients, as the difference has bounded-below support and an exponential tail. This contradiction is distinct from the joint limit and completes Corollary~\ref{cor:interval}. No assumption about exact pole locations or contour deformations across the cut is involved.

\section{Fixed-geometry tail check and literature boundary}
For a consistency check, construct the time primitive at fixed \(\kappa\). By (\ref{eq:static}), the static Green kernel (bounded in \(x\) for each fixed \(y\)) is \(a(\min(x,y))b(\max(x,y))\), with derivative jump \(-1\). Give the primitive \(\phi^{(1)}\) initial displacement
\[
 q(x)=-\int a(\min(x,y))b(\max(x,y))g(y)\,\dd y,\qquad
 \partial_t\phi^{(1)}(0,x)=0.
\]
Then \(L_\kappa q=-g\); differentiating its wave evolution yields (\ref{eq:aux}), i.e., \(T\phi^{(1)}=\phi\). Left of the support \(q\) is a constant multiple of \(a=r\), initially stationary and regular through the horizon by the same finite-speed slice construction. On the right \(q=-F_{\kappa0}b_\kappa\) and is stationary for early \(u<-b\) near null infinity. Expansion of the radial integral gives
\[
 b_\kappa=1+M/r+O(r^{-2}),\qquad \partial_r b_\kappa=-M/r^2+O(r^{-3}).
\]
Consequently the first time-inverted spherical Newman--Penrose constant in the usual convention is
\[
 I_0[\psi^{(1)}]=\lim_{r\to\infty}r^2\partial_r|_u\phi^{(1)}=M F_{\kappa0}.
\]
The original constant vanishes by early zero radiation. The primitive scalar tends to zero at spatial infinity (so an arbitrary constant scalar addition is not allowed), and is smooth at the horizon. At fixed subextremal geometry these smooth compact original data fall under the vanishing-NP spherical tail theorem of \cite[Theorem 1.1, Sect. 9 and Proposition 10.1]{AAG18}, which gives \(D_\kappa(u)\sim-2I_0[\psi^{(1)}]u^{-2}\) at future null infinity in this retarded convention. One may join the initial slice to an early outgoing null segment outside causal support for that setup. This agrees with the sign and factor derived from the logarithm. The higher-angular-mode main theorems in \cite{AAG23} do not supply the spherical coefficient; the cited spherical result is from \cite{AAG18}. Neither is used for uniform control as redshift degenerates.

More specifically, \cite{GSK} uses numerical evolution of horizon-penetrating data and finite-radius extraction of the Ori coefficient (its spherical RN analysis weights the field by a time and radial factor). Its transient behavior is not an exact raw-radiation transfer theorem. The observable of \cite[Eq. (1)]{BKS} combines the time-weighted radiation with its integral, and its intermediate-time near-extremal behavior is likewise distinct from the raw trace used here. The present result does not contradict those modified observables or transient numerical findings. It explains why such distinctions matter: the independent far-zone scattering term is at the same order as any proposed common horizon-only raw signal. The familiar fixed-geometry tail alone does not prove this survival on the joint scaled window; the uniform normalized left estimate (\ref{eq:leftslope}), the full outgoing vector (\ref{eq:bexpand}), the joint quotient (\ref{eq:quotient}), and the low- and high-frequency bounds (\ref{eq:lowbound}) and (\ref{eq:high}) are the necessary additional analysis.

\section{Conclusion and verification scope}
A regular perturbation strictly inside a fixed horizon collar, with zero initial horizon jet, has a nonzero independent scattering moment at the \(\kappa^2\) raw radiation scale. Its scaled weak shape is \(-2MF_*\xi^{-2}\), on every positive observation window, for exactly the same nonzero horizon datum and calibrated clock as the baseline. This falsifies common initial-horizon-only leading transfer within the nondegenerate class specified above. The result is not a no-hair theorem about general fields or geometries, an observational inference, a baseline expansion, or a statement at a specified singleton. Restricting the data to an artificially one-dimensional class, removing the independent nuisance functional by extra information, or using a different observable is outside the theorem.

The argument is analytic: the exact physical wave operator, finite propagation, energy positivity, explicit static solutions, ordered Volterra integrals, uniform matching, distributional Fourier inversion, and Baire's theorem furnish the proof. No observational data, numerical evolution, spectral truncation, or computational checker is required. The public literature supplies motivation and an independent fixed-geometry consistency check, not an unproved exchange of limits.

\section*{AI disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author’s direction. The author personally checked and understood some, but not all, parts of the work.

\bibliographystyle{unsrt}
\bibliography{T172_A_Rev1}
\end{document}